\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,textwidth=158mm,textheight=245mm,centering]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Suhan Li},pdftitle={Maximally many ultrafilter lifts through a discrete Magidor product}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ZFC}{\mathsf{ZFC}}

\newcommand{\PP}{\mathbb P}
\newcommand{\Pow}{\mathcal P}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Maximally many ultrafilter lifts]{Maximally many ultrafilter lifts\\ through a discrete Magidor product}
\author{Suhan Li}
\thanks{ORCID \href{https://orcid.org/0009-0007-0341-1744}{0009-0007-0341-1744}. 
Preprint distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\subjclass[2020]{Primary 03E55. Secondary 03E35, 03E05.}
\keywords{Magidor product, Prikry forcing, ultrafilter extensions, strong compactness}
\date{29 December 2026}
\begin{document}
\begin{abstract}
Let $\kappa$ be strongly compact and let $\Delta$ be a cofinal discrete
set of measurable cardinals below $\kappa$, equipped with normal measures
of Mitchell order zero. We construct a uniform $\kappa$-complete
ultrafilter on $\kappa$ which has $2^{2^\kappa}$ distinct $\kappa$-complete
extensions after the discrete Magidor product. This is the largest
possible number. To prescribe a small family of signs we add a first
Prikry point at just one coordinate and delete a single point at each
of the other coordinates in its block. A single lifted fine ultrafilter
on ground sets of requirements then yields all the extensions.
\end{abstract}
\maketitle

\section{The number of lifts}

Benhamou and Goldberg \cite[Question 7.1]{BG} ask for a description
of countably complete extensions of ground ultrafilters after a discrete
Magidor product. In particular they ask whether the number must be
countable. Following Question~7.3 they conjecture that strong compactness
allows uncountably many lifts. We answer the counting question for a
suitable ground ultrafilter and attain the maximum in the cofinal case.

\begin{theorem}\label{main}
Work in $\ZFC$. Suppose $\kappa$ is strongly compact and
$\Delta\subseteq\kappa$ is a cofinal discrete set of measurable cardinals.
For each $\delta\in\Delta$ fix a normal measure $U_\delta$ of Mitchell
order zero. Let $\PP$ be the associated Magidor support product of
Prikry forcings. There is a uniform $\kappa$-complete ultrafilter $W_0$
on $\kappa$ in $V$ such that, for every $V$-generic $G\subseteq\PP$,
in $V[G]$ the following hold.
\begin{enumerate}
\item $\kappa$ remains strongly compact.
\item $2^\kappa$ and $2^{2^\kappa}$ have their ground cardinal values.
\item Exactly $2^{2^\kappa}$ distinct $\kappa$-complete ultrafilters on
$\kappa$ extend $W_0$.
\end{enumerate}
\end{theorem}

An extension contains every member of the old ultrafilter, so its trace
on old subsets is exactly the old ultrafilter. The same count holds
for countably complete extensions of this particular $W_0$, by the
absolute upper bound on the number of families of subsets. The theorem
does not classify the extensions of an arbitrary ultrafilter. The
cofinality assumption on $\Delta$ is explicit. In particular we do not
require strongly compact cardinals below $\kappa$.

Here is the idea of the construction. Index the generic first points in
blocks, one coordinate for each possible truth table on short binary
strings. A ground tuple of points can be forced to match exactly one
coordinate in its block. The matching table then prescribes the signs of
many sets simultaneously. We first construct a ground ultrafilter that
can supply such tuples inside each of its members.

\section{Background on the product}

Discreteness means $\sup(\Delta\cap\delta)<\delta$ for $\delta\in\Delta$.
A condition $q$ specifies a pair $(t^q_\delta,B^q_\delta)$ at every
$\delta\in\Delta$. The stem $t^q_\delta$ is a finite increasing sequence
in $\delta$ and $B^q_\delta\in U_\delta$ lies above all its entries.
Only finitely many stems are nonempty. An extension end-extends each
stem with points of its old tail and shrinks the tail. One may shrink
tails simultaneously at arbitrarily many coordinates. We use the
presentation of \cite[Notation 2.5, Definition 2.9 and Corollary 2.10]{BG}.
Numbered background results refer to the arXiv version listed below.

We use two facts from Benhamou and Goldberg. The first is the
$\kappa^+$-chain condition \cite[Proposition 2.7 and Corollary 2.10]{BG}.
The second is the canonical extension construction of
\cite[\S3.1, especially Lemma 3.4 and Definition 3.6]{BG}.
For a ground $\kappa$-complete ultrafilter $D$ on a ground set $Z$,
there is a $\kappa$-complete ultrafilter $D^*$ on the same set $Z$
in $V[G]$ extending $D$. The freedom to use an arbitrary $Z$ will be
important.

For clarity, the latter fact uses the ground ultrapower $j$ by $D$.
In the nonprincipal case, the complete iteration $i$ of the tail
measures above $\kappa$ supplies, via its indiscernibles, a generic
filter $H$ for the iterated tail. Every $j(q)$ for $q\in G$ has the
old lower part $q$ and a tail with empty stems. The iterated images of
these pure tails belong to $H$. The resulting lift of $i\circ j$ to
the extension gives $D^*$ at the seed $i([\mathrm{id}]_D)$.
We use this result of \cite{BG} throughout.

\begin{lemma}\label{preserve}
In $V[G]$, $\kappa$ is strongly compact.
\end{lemma}
\begin{proof}
By Kaplan's normal measure theorem as stated in \cite[Theorem 1.1]{BG},
a ground normal measure on $\kappa$ generates a normal ultrafilter in
the extension. In particular $\kappa$ remains measurable. For every
ordinal $\lambda\geq\kappa$ take in $V$ a fine $\kappa$-complete
ultrafilter on $Z=(\Pow_\kappa(\lambda))^V$, where $\Pow_\kappa(Y)$
denotes the subsets of $Y$ of size less than $\kappa$. The canonical
extension on $Z$ still contains each set $\{z\in Z:\alpha\in z\}$
for $\alpha<\lambda$. Push it along the inclusion of $Z$ into the
new $\Pow_\kappa(\lambda)$. This gives the fine ultrafilter formulation
of strong compactness in $V[G]$.
\end{proof}

\section{Ground rectangles}

All objects in this section are constructed in $V$. Set
\[
 R={}^{\kappa}2,\qquad R_\xi={}^{\xi}2,\qquad
 C_\xi={}^{R_\xi}2\quad(\xi<\kappa).
\]
Thus each $c\in C_\xi$ assigns a bit to every binary string of length
$\xi$. Since $\kappa$ is strongly inaccessible,
$\theta_\xi=|C_\xi|=2^{2^{|\xi|}}<\kappa$. Fix a well-order of $C_\xi$
of type $\theta_\xi$.

In the increasing enumeration of $\Delta$, allocate successive blocks
of lengths $\theta_\xi$ for $\xi<\kappa$. Indeed the order type of
$\Delta$ is $\kappa$, every partial sum of fewer than $\kappa$ block
lengths is below $\kappa$ by regularity, and the full sum is $\kappa$
since every length is positive. Label the members of block $\xi$ by
$\delta_{\xi,c}$ in the chosen order. Each block is bounded in $\kappa$
and the first members of the blocks tend to $\kappa$.

Let
\[
 I_\xi=\prod_{c\in C_\xi}\delta_{\xi,c},\qquad
 I=\{(\xi,f):\xi<\kappa,\ f\in I_\xi\}.
\]
The size of each nonempty $I_\xi$ is below $\kappa$, since both the
number of factors and their supremum are below $\kappa$ and $\kappa$
is strong limit. Hence $|I|=\kappa$. For $\gamma<\kappa$ and
$\vec B\in\prod_{\delta\in\Delta} U_\delta$ put
\[
 L(\gamma,\vec B)=
 \{(\xi,f)\in I:\xi\geq\gamma,\ 
                (\forall c\in C_\xi)\ f(c)\in B_{\delta_{\xi,c}}\}.
\]

\begin{lemma}\label{rect}
There is a uniform $\kappa$-complete ultrafilter $W$ on $I$ containing
every $L(\gamma,\vec B)$.
\end{lemma}
\begin{proof}
Each rectangle meets every block beyond its threshold by choice.
Given $\eta<\kappa$ rectangles, choose a common threshold above all
their thresholds and so far out that all later coordinates exceed
$\eta$. At each such coordinate intersect the $\eta$ given tails.
The intersection belongs to the coordinate measure by its completeness.
At earlier coordinates use the whole coordinate cardinal. The resulting
rectangle refines all the given rectangles. Thus the supersets of
rectangles form a proper $\kappa$-complete filter.

By strong compactness extend this filter to a $\kappa$-complete
ultrafilter $W$. Explicitly, on the small subsets of the filter take
a fine $\kappa$-complete ultrafilter, choose a point of the intersection
for each small subset, and push the fine ultrafilter forward by this
choice function. Every set of fewer than $\kappa$ points meets a bounded
set of blocks and so misses a tail in $W$. This proves uniformity.
\end{proof}

\section{One first point determines the signs}

Pass to $V[G]$. All index sets $R,R_\xi,C_\xi,I_\xi,I$ keep their
ground meanings. Let $p_{\xi,c}$ be the first generic Prikry point at
coordinate $\delta_{\xi,c}$. Denseness of conditions with a nonempty
stem there gives this point. For $x=(\xi,f)\in I$ take $\chi(x)$ to be
the first $c\in C_\xi$ for which $p_{\xi,c}=f(c)$, using the old
well-order. If there is no match, use the zero table. For $r\in R$ put
\[
 A_r=\{(\xi,f)\in I:\chi(\xi,f)(r\res\xi)=1\},\qquad
 A_r^1=A_r,\qquad A_r^0=I\setminus A_r .
\]

\begin{lemma}\label{density}
For every $X\in W$, every $J\in(\Pow_\kappa(R))^V$ and every
$\varepsilon:J\to2$ in $V$,
\[
             X\cap\bigcap_{r\in J}A_r^{\varepsilon(r)}
                      \ne\varnothing.
\]
\end{lemma}
\begin{proof}
Fix the ground parameters and start with any ground condition $q$.
For each pair of distinct members of $J$ take the first coordinate
of disagreement. There are fewer than $\kappa$ such pairs. By regularity
there is a $\gamma<\kappa$ such that the restrictions to $\xi$ of
members of $J$ are pairwise distinct whenever $\xi\geq\gamma$.
Increase $\gamma$ past every block with a nonempty stem of $q$.

By Lemma~\ref{rect} choose $(\xi,f)\in X\cap L(\gamma,\vec B^q)$.
All stems of this block are empty and every $f(a)$ is in the current
tail at $\delta_{\xi,a}$. In the ground choose $c\in C_\xi$ with
\[
                  c(r\res\xi)=\varepsilon(r)\qquad(r\in J),
\]
assigning zero to all other strings. At $\delta_{\xi,c}$ put the
singleton stem $\seq{f(c)}$ and cut the tail above $f(c)$. At every
other coordinate $\delta_{\xi,a}$ of this block leave the stem empty
and remove $f(a)$ from the tail. Both operations preserve measure one.
Leave all other blocks unchanged.

This is an extension of $q$ since only one new stem is nonempty.
It forces a unique match at $(\xi,f)$, namely $c$, by the coordinate
conditions
\[
         p_{\xi,c}=f(c),\qquad
         p_{\xi,a}\ne f(a)\quad(a\in C_\xi\setminus\{c\}).
\]
Hence it forces the chosen point to be in the required intersection.
The dense set so obtained is in the ground for each fixed triple of
parameters. Genericity proves the lemma.
\end{proof}

The ground restriction on $\varepsilon$ matters. An arbitrary new
assignment on an old small $J$ need not be coded by an old truth table.
We will only need the old assignments and old small tests.

\section{One fine measure for all assignments}

Put $S=({}^{R}2)^V$. The following construction avoids having to
take intersections of newly assembled small families of ground sets.

\begin{proposition}\label{many}
There is in $V[G]$ an injection $\sigma\mapsto W_\sigma$ from $S$
to the $\kappa$-complete ultrafilters on $I$ extending $W$.
\end{proposition}
\begin{proof}
In the ground form the disjoint union of labels and its small subsets
\[
 Y=(\{0\}\times W)\cup(\{1\}\times R),\qquad
 Z=(\Pow_\kappa(Y))^V .
\]
Use ground strong compactness to fix a fine $\kappa$-complete
ultrafilter $D$ on $Z$. In the extension use its canonical lift $D^*$
on this same $Z$. For every $y\in Y$ we still have
\begin{equation}\label{fine}
                     \{z\in Z:y\in z\}\in D^*.
\end{equation}

Fix $\sigma\in S$. For $z\in Z$ put
\[
 X_z=\bigcap\{X:(0,X)\in z\},\qquad
 J_z=\{r:(1,r)\in z\},
\]
where the empty intersection is $I$. Since $z$ is old and small in
the ground, $X_z\in W$ by ground completeness, $J_z$ is old and small,
and $\sigma\res J_z$ belongs to $V$. By Lemma~\ref{density} we may
choose in $V[G]$, simultaneously for all $(\sigma,z)\in S\times Z$,
\[
           h_\sigma(z)\in X_z\cap
                         \bigcap_{r\in J_z} A_r^{\sigma(r)}.
\]
Let $W_\sigma$ be the image of $D^*$ under $h_\sigma$. Concretely,
\[
       B\in W_\sigma\ \Longleftrightarrow\
       \{z\in Z:h_\sigma(z)\in B\}\in D^*
                         \qquad(B\subseteq I).
\]
Preimages commute with complements and intersections. Thus $W_\sigma$
is an ultrafilter complete for all families of size less than $\kappa$
in the extension, since $D^*$ has that completeness.

Apply \eqref{fine} first to $(0,X)$ and then to $(1,r)$. We obtain
$W\subseteq W_\sigma$ and $A_r^{\sigma(r)}\in W_\sigma$ for each
$r\in R$. Two different assignments prescribe complementary sets at
some label, and hence yield different ultrafilters.
\end{proof}

The distinction between old tests and new completeness is useful here.
The selector has domain consisting solely of old tests. Closure under
new small intersections comes from the lifted measure on that domain.
In particular the proof of Proposition~\ref{many} uses no covering lemma.

\begin{proof}[Proof of Theorem~\ref{main}]
By Lemma~\ref{preserve}, $\kappa$ remains a cardinal. Put
$\lambda=(2^\kappa)^V$ and $\nu=(2^\lambda)^V$. The $\kappa^+$-chain
condition preserves both cardinals. In $V$, $|\PP|\leq\lambda$ by
counting the coordinate conditions and using
$\lambda^\kappa=\lambda$. There are at most $\lambda$ antichains with
bit assignments, since each has size at most $\kappa$. A name for a
subset of $\kappa$ can be represented by one such decision antichain
per ordinal below $\kappa$. Thus there are at most $\lambda^\kappa
=\lambda$ possible interpretations in the extension. Similarly for
subsets of $\lambda$ the bound is $\lambda^\lambda=2^\lambda=\nu$
as calculated in $V$. The ground subsets give both reverse inequalities.

It follows that $|S|=\nu=2^{2^\kappa}$ in the extension.
Proposition~\ref{many} attains the upper bound $|\Pow(\Pow(I))|$.
Transport $W$ and all its extensions along the same ground bijection
$I\to\kappa$. The ground image is the desired $W_0$.
\end{proof}

\section{Bounded products}

The cofinality requirement has a sharp counterpart for the possibility
of multiple lifts. We include the usual small forcing argument.

\begin{proposition}
If $\Delta$ is bounded in $\kappa$, every ground $\kappa$-complete
ultrafilter on $\kappa$ has a unique ultrafilter extension after the
product. The unique extension is $\kappa$-complete.
\end{proposition}
\begin{proof}
Inaccessibility gives $|\PP|<\kappa$ and then
$|\mathbb B|<\kappa$ for its complete Boolean algebra.
For a name $\dot A$ for a subset of $\kappa$, take the ground map
$\alpha\mapsto\|\check\alpha\in\dot A\|_{\mathbb B}$.
By completeness the ground ultrafilter contains one of its fibers.
On that fiber membership in the interpretation of $\dot A$ is constant,
according as the common Boolean value belongs to the generic ultrafilter
or not. Every extension must therefore make the same decision about
every subset. Existence with the stated completeness follows from the
canonical extension construction.
\end{proof}

\section*{Scope of the Lean verification}
The file \texttt{SignedLifts.lean} checks the one-stem extension,
the truth-table density argument, the reading of a unique match and
the fine-measure injection. The two universes are connected on paper.
In \texttt{ProductInput} the ground certificate is supplied for old
conditions, and \texttt{small} can be interpreted as membership in
$Z$. Under this interpretation \texttt{coverW} uses $X_z$ and
\texttt{coverR} uses $J_z$ itself. The two assumptions need no assertion
about new small families. The code also checks uniqueness given a
constant Boolean fiber. The construction of the rectangle filter,
the cited preservation results and the cardinal counts remain external.

\medskip
\begingroup\footnotesize
\noindent\textit{Provenance and AI disclosure.}
This manuscript develops a \href{https://github.com/Infinilux/xiaoti-kuangzuo/blob/1dde37b7e67dc811e36012c93eb9699c6ce87049/problems/benhamou-goldberg-magidor-maximal-lifts/PaperProof.md}{research note in the Infinilux repository}.
The mathematical arguments, exposition and Lean supplement were generated
primarily by AI using OpenAI Codex. No part of the argument has been
independently checked and understood by a human reviewer. The automated
checks cover only the results specified above.
\par\endgroup
\end{document}